\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\eps}{\varepsilon}
\newcommand{\binomtwo}[1]{\tbinom{#1}{2}}
\newcommand{\leg}[2]{\Bigl(\frac{#1}{#2}\Bigr)}

\title[The fifth-order mock theta functions modulo 4]{The fifth-order mock theta functions $\psi_0$, $\psi_1$, $f_0$, $f_1$ modulo $4$}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{1 January 2027}

\begin{document}

\begin{abstract}
We determine the coefficients of Ramanujan's fifth-order mock theta functions $\psi_0$ and $\psi_1$ modulo $4$, and with them those of $f_0$ at odd and of $f_1$ at even indices. Let $D=60n-1$ for $\psi_0$ and $D=60n+11$ for $\psi_1$. The $n$-th coefficient is congruent modulo $4$ to $H(D)+2A(D)$, where $H$ is the Hurwitz class number and $A(D)$ counts the representations of $D$ by the indefinite form $15y^2-x^2$ in a fundamental domain, with a condition on $x$ modulo $30$; in another form, the sum or difference of $\psi_0$, $\psi_1$ and the first members of two families of $q$-hypergeometric series of Bringmann, Lovejoy and Rolen, whose coefficients are those of Maass wave forms, has the coefficients $H(D)+R(D)$ modulo $4$, where $R(D)$ is the number of all such representations. It follows that a coefficient is odd exactly if $D=p^{4a+1}m^2$ with a prime $p\nmid m$ (a theorem of Wang), that it is $\equiv2$ modulo $4$ exactly if $D=p^{4a+1}q^{4b+1}m^2$ with two primes $p,q\nmid m$ satisfying a condition on the Legendre symbol $(p/q)$ whose sign depends on whether the prime ideals above $p$ and $q$ in $\mathbb{Q}(\sqrt{15})$ are principal, and that it is divisible by $4$ otherwise. For every prime $p\ge7$, $p\not\equiv11,59$ modulo $60$, this gives $(p-1)/2$ congruences $c(p^2n+r)\equiv0$ modulo $4$ for each of $\psi_0$, $\psi_1$; for example $c(\psi_0;49n+2)\equiv0$. The proof combines the Hecke--Rogers identities of Andrews with a relation between the class numbers $H(D-15y^2)$ and a finite sum over the representations of $D$ by $15y^2-x^2$, which we prove by an indefinite theta series. This extends to the fifth order the theorems of Chen and Garvan for mock theta functions of orders $2$, $3$, $6$ and $8$. The results are formalised in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{The question}
The coefficients of Ramanujan's mock theta functions are integers, and for many of the functions it is known when they are odd. Wang \cite{Wa} proved such parity theorems; among them, for the fifth-order functions $\psi_0$ and $\psi_1$ \cite[Theorems 5.3, 5.4]{Wa}: the coefficient of $q^n$ in $\psi_0$ is odd if and only if $60n-1=p^{4a+1}m^2$ with a prime $p\nmid m$, and the same holds for $\psi_1$ with $60n+11$. Chen and Garvan \cite{CG} went from the modulus $2$ to the modulus $4$ for mock theta functions of orders $2$, $3$, $6$ and $8$, by relating the coefficients to Hurwitz class numbers; for the second-order function $A(q)$, for example, the coefficient of $q^n$ is $\equiv2$ modulo $4$ if and only if $8n-1=p_1^{4a+1}p_2^{4b+1}m^2$ with two primes for which $\leg{p_1}{p_2}=-1$ \cite[Theorem 3.2]{CG}. At the end of their paper they raise the question of such extensions of parity theorems of Wang. The fifth order is not among their cases. Here we treat the functions $\psi_0$, $\psi_1$, and $f_0$, $f_1$ on half of the indices.

\subsection*{Results}
The notation is that of Section \ref{sec:results}: $c(g;n)$ is the coefficient of $q^n$ in $g$, $H(D)$ is the Hurwitz class number, and the number attached to a coefficient is $D=60n-1$ for $\psi_0$ and $D=60n+11$ for $\psi_1$.

\emph{The congruence} (Theorem \ref{thm:master}). For these $D$,
\[
c(\psi_0;n)\equiv H(D)+2A(D),\qquad c(\psi_1;n)\equiv H(D)+2B(D)\pmod4,
\]
where $A(D)$ and $B(D)$ count the solutions of $15y^2-x^2=D$ with $y>0$, $0<x<3y$ and $x$ in one or the other of two sets of residues modulo $30$. The difference $A(D)-B(D)$ is the coefficient of $q^n$ in one of the two series
\[
\cM_0(q)=\sum_{n\ge0}(-1)^nq^{(n+1)(n+2)/2}(q;q)_n,\qquad\cM_1(q)=\sum_{n\ge0}(-1)^nq^{n(n+1)/2}(q;q)_n,
\]
which differ from $\psi_0$, $\psi_1$ only by signs and are the first members of two of the families of $q$-hypergeometric series of Bringmann, Lovejoy and Rolen \cite{BLR} whose coefficients are those of Maass wave forms. So the theorem can also be read as: $\psi_0-\cM_0$ and $\psi_1+\cM_1$ are, modulo $4$, the generating functions of $H(D)+R(D)$, where $R(D)=A(D)+B(D)$ is half the number of ideals of norm $D$ in $\Z[\sqrt{15}]$.

\emph{The classification} (Theorem \ref{thm:class}). Write $D=D_0f^2$ with $D_0$ squarefree. The coefficient is odd exactly if $D_0=p$ is a prime and $v_p(D)\equiv1\pmod4$; this is Wang's theorem. It is $\equiv2$ modulo $4$ exactly if $D_0=pq$ with two primes, $v_p(D)\equiv v_q(D)\equiv1\pmod4$, and
\begin{align*}
&\leg pq=+1\ \text{ and }\ p,q\equiv\pm7,\pm17\pmod{60},\\
\text{or}\quad&\leg pq=-1\ \text{ and }\ p,q\not\equiv\pm7,\pm17\pmod{60}.
\end{align*}
In all other cases it is divisible by $4$. The same holds for $c(f_0;n)$ with odd $n$ and for $c(f_1;n)$ with even $n$, which are coefficients of $\psi_0$ and $\psi_1$ (Lemma \ref{lem:f}). For example, $c(\psi_1;6)=2$ with $D=371=7\cdot53$ and $\leg7{53}=+1$, and $c(\psi_0;2)=0$ with $D=119=7\cdot17$ and $\leg7{17}=-1$.

Compared with the theorem of Chen and Garvan quoted above, the condition on $\leg pq$ is reversed for the primes $\equiv\pm7,\pm17$ modulo $60$. These are the primes that split in $\Q(\sqrt{15})$ into prime ideals that are not principal (Lemma \ref{lem:primes}). The class $2$ modulo $4$ has two sources (Remark \ref{rem:counts}). For $D_0=pq$ with both exponents $\equiv1\pmod4$, the class number $H(D)$ is $\equiv2$ if and only if $\leg pq=-1$ (Lemma \ref{lem:H4}), and the term $2A(D)$ or $2B(D)$ from the indefinite form is $\equiv2$ if and only if $p$ and $q$ are such primes (Lemma \ref{lem:T}); when both are $\equiv2$, they cancel.

\emph{Progressions} (Corollary \ref{cor:prog}). Let a prime $p\ge7$ divide $D$ exactly once. If $\leg{D/p}p=-1$ and $p\equiv\pm7,\pm17\pmod{60}$, or if $\leg{D/p}p=+1$ and $p\not\equiv\pm7,\pm17\pmod{60}$, then the coefficient is divisible by $4$ (for $p\equiv11,59$ if in addition $D/p$ is not a square). For $p\not\equiv11,59\pmod{60}$ this is a set of $\frac{p-1}2$ congruences $c(p^2n+r)\equiv0\pmod4$ for each of $\psi_0$ and $\psi_1$; the first are
\[
c(\psi_0;49n+r)\equiv0\quad(r=2,30,44),\qquad c(\psi_1;49n+r)\equiv0\quad(r=20,34,41)\pmod4 .
\]
These six progressions were found by a numerical scan, and the work began with the question where they come from.

\emph{A class number relation} (Theorem \ref{thm:cnr}). For $D\equiv3\pmod4$, $D\equiv\pm1\pmod5$,
\[
\sum_{y\in\Z}(-1)^y\,H(D-15y^2)=\sum_{\substack{15y^2-x^2=D\\ y>0,\ 0<x<3y}}(-1)^{y-1}\,(3y-x).
\]
For $D=59$ this is $H(59)-2H(44)=3-8=-5$, and the right side has the one term $x=1$, $y=2$.

\subsection*{The proof}
After multiplication by $\theta_4(q)=\sum_k(-1)^kq^{k^2}$, which is a unit in $\Z[[q]]$, both sides of the congruence become sums over the same set. On the left, the Hecke--Rogers identities of Andrews for $\theta_4\psi_0$ and $\theta_4\psi_1$ (Theorem \ref{thm:hecke}) express the coefficients as sums of signs over the solutions of $15y^2-x^2=D$ in the fundamental domain (Proposition \ref{prop:bij}); the same change of variables turns the identities of Bringmann, Lovejoy and Rolen for $\cM_0$, $\cM_1$ into the statement about $A-B$. On the right, $\theta_4(q)\sum_nH(60n-1)q^n$ has the coefficients $\sum_k(-1)^kH(D-60k^2)$; these agree modulo $4$ with the left side of the class number relation (Lemma \ref{lem:parity}), so they are a sum over the same solutions with the weights $(-1)^{y-1}(3y-x)$. Modulo $4$ the two families of weights differ by $1\pm\kappa$ with the sign $\kappa=\pm1$ that defines $A$ and $B$ (Section \ref{sec:proofmaster}). The classification then needs the two terms modulo $4$ separately: $2A(D)$ by a character of order $4$ on $\Z[\sqrt{15}]$, and $H(D)$ by the formula for $H(D_0f^2)$ and the class number of $\Q(\sqrt{-pq})$ modulo $4$ (Section \ref{sec:class}).

The class number relation is proved in Section \ref{sec:cnr} without holomorphic projection: the non-holomorphic part of $\theta_4(15\tau)$ times Zagier's completed class number series is cancelled by a completed indefinite theta series for the form $15y^2-x^2$ with a linear factor; the difference is a holomorphic modular form of weight $2$ on $\Gamma_0(240)$, whose part in the classes of $D$ in question vanishes by the valence formula and a finite computation.

\subsection*{What is new, and what is not}
Known, and attributed in the text: the Hecke--Rogers identities for $\theta_4\psi_0$, $\theta_4\psi_1$ (Andrews \cite[Theorem 9]{An86}; one of the two is misprinted there, see Section \ref{sec:hecke}) and for $\cM_0$, $\cM_1$ (Bringmann, Lovejoy and Rolen \cite[Proposition 3.2]{BLR}), which we prove again from two Bailey pairs because the same two pairs give all four; the parity of the coefficients and the role of $\Z[\sqrt{15}]$ (Wang); the existence of class number relations of the kind of Theorem \ref{thm:cnr}, with an infinite sum on the right (Mertens \cite[Theorem 5.4]{Me}); the class number of $\Q(\sqrt{-pq})$ modulo $4$ (Pizer \cite[Proposition 4]{Pi}; see also \cite[Theorem 2.3]{CG}); and the plan of going from the modulus $2$ to $4$ through class numbers (Chen and Garvan). We did not find in the literature: a result modulo $4$ for a mock theta function of the fifth order; a relation between $\psi_0$, $\psi_1$ and the class numbers $H(60n-1)$, $H(60n+11)$; the congruence $\psi_i\equiv\cM_i$ modulo $2$ as a link to the series of \cite{BLR}; and the relation of Theorem \ref{thm:cnr} with its finite right side. What was searched is said in Section \ref{sec:comp}.

\subsection*{What is assumed}
The proofs are complete given the following statements from the literature, which are quoted where they are used: Bailey's lemma and the inversion of Bailey pairs; two of the relations between the fifth-order functions from Ramanujan's last letter, proved by Watson \cite{Wat}; the multiplier of the theta function and Zagier's theorem on the completed class number series \cite{HZ}; the theorem of Vign\'eras on theta series of indefinite forms \cite{Vi2}, which we could read only in her summary, with the level and the character as in \cite{Ri} (see the proof of Proposition \ref{prop:Nmod}); the valence formula; the formula for $H(D_0f^2)$, genus theory, and Pizer's congruence for $h(-pq)$. The formalisation (Section \ref{sec:comp}) assumes none of them.

\subsection*{What is not in this paper}
The mock theta functions of the tenth order, for which the project has congruences modulo $4$ and $8$ by the same method; they are planned as a sequel. The other functions of the fifth order, and the coefficients of $f_0$ at even and of $f_1$ at odd indices, which by the proof of Lemma \ref{lem:f} involve the functions $\phi_0$, $F_0$ and $\phi_1$, $F_1$ as well. Congruences modulo $8$ for $\psi_0$, $\psi_1$.

\subsection*{Plan}
Section \ref{sec:results}: notation and statements. Section \ref{sec:hecke}: the four Hecke--Rogers identities. Section \ref{sec:indef}: the form $15y^2-x^2$, the bijection with the fundamental domain, and the parity. Section \ref{sec:cnr}: the class number relation. Section \ref{sec:parity}: the parity of $H(D-15y^2)$. Section \ref{sec:proofmaster}: proof of Theorem \ref{thm:master}. Section \ref{sec:class}: the character, the two terms modulo $4$, and the proofs of Theorem \ref{thm:class} and Corollary \ref{cor:prog}. Section \ref{sec:comp}: formalisation, computations, the literature search, and the concordance with the notes of the project.

\section{Notation and results}\label{sec:results}

\subsection{The functions}
All series are formal power series in $q$ with integer coefficients unless something else is said, and $c(g;n)$ is the coefficient of $q^n$ in $g$. We write $(a;q)_n=\prod_{k=0}^{n-1}(1-aq^k)$, $(a;q)_\infty=\prod_{k\ge0}(1-aq^k)$, and $\binomtwo{n}=n(n-1)/2$. Four of Ramanujan's mock theta functions of the fifth order are
\begin{align*}
\psi_0(q)&=\sum_{n\ge0}q^{(n+1)(n+2)/2}(-q;q)_n,&\psi_1(q)&=\sum_{n\ge0}q^{n(n+1)/2}(-q;q)_n,\\
f_0(q)&=\sum_{n\ge0}\frac{q^{n^2}}{(-q;q)_n},&f_1(q)&=\sum_{n\ge0}\frac{q^{n^2+n}}{(-q;q)_n}.
\end{align*}
Further
\[
\theta_4(q)=\sum_{k\in\Z}(-1)^kq^{k^2}=\frac{(q;q)_\infty}{(-q;q)_\infty},
\]
and the two series
\begin{equation}\label{eq:M}
\cM_0(q)=\sum_{n\ge0}(-1)^nq^{(n+1)(n+2)/2}(q;q)_n,\qquad\cM_1(q)=\sum_{n\ge0}(-1)^nq^{n(n+1)/2}(q;q)_n .
\end{equation}
In the notation of Bringmann, Lovejoy and Rolen \cite[(1.4)]{BLR}, $\cM_1(q)=F_1(1,1;q)$ and $\cM_0(q)=-F_3(1,1;q)$; these are the first members of their families of $q$-hypergeometric series whose coefficients are those of Maass wave forms. Since $(-q;q)_n\equiv(q;q)_n$ modulo $2$,
\begin{equation}\label{eq:mod2}
\psi_0(q)\equiv\cM_0(q),\qquad\psi_1(q)\equiv\cM_1(q)\pmod 2 ,
\end{equation}
term by term. The first coefficients are $\psi_0=q+q^3+q^4+q^6+q^7+\cdots$, $\psi_1=1+q+q^2+q^3+q^4+q^5+2q^6+\cdots$, $\cM_0=q-q^3+q^4+q^6-q^7-\cdots$, $\cM_1=1-q+q^2+q^3-q^4-q^5+q^7+\cdots$.

\subsection{Class numbers}
For an integer $D$, $H(D)$ is the Hurwitz class number: for $D>0$ the number of classes of positive definite binary quadratic forms of discriminant $-D$ under $\mathrm{SL}_2(\Z)$, where the classes of the multiples of $x^2+y^2$ and of $x^2+xy+y^2$ are counted with the weights $\frac12$ and $\frac13$; $H(0)=-\frac1{12}$; and $H(D)=0$ if $D<0$ or $D\equiv1,2\pmod 4$. If $D\equiv11$ or $59\pmod{60}$, then $D\equiv3\pmod4$ and $D$ is not $3$ times a square, so $H(D)$ is a positive integer.

\subsection{The form $15y^2-x^2$}
For a positive integer $D$ let
\[
\cF(D)=\bigl\{(x,y)\in\Z^2:\ 15y^2-x^2=D,\ y>0,\ 0<x<3y\bigr\}.
\]
Except in Section \ref{sec:cnr}, $D\equiv59$ or $D\equiv11\pmod{60}$; the first case belongs to $\psi_0$, with $D=60n-1$, and the second to $\psi_1$, with $D=60n+11$. Then for $(x,y)\in\cF(D)$ we have $x^2\equiv-D\pmod{15}$ and $x^2+y^2\equiv1\pmod4$, so exactly one of $x,y$ is even, and
\begin{align*}
x&\equiv\pm1,\pm4,\pm11,\pm14\pmod{30}&&\text{if }D\equiv59\pmod{60},\\
x&\equiv\pm2,\pm7,\pm8,\pm13\pmod{30}&&\text{if }D\equiv11\pmod{60}.
\end{align*}
We define a sign $\kappa(x)=\kappa_D(x)$:
\begin{equation}\label{eq:kappa}
\begin{aligned}
D\equiv59:\qquad&\kappa(x)=+1\ \text{ for }x\equiv\pm1,\pm4,&\quad&\kappa(x)=-1\ \text{ for }x\equiv\pm11,\pm14\pmod{30};\\
D\equiv11:\qquad&\kappa(x)=+1\ \text{ for }x\equiv\pm2,\pm7,&\quad&\kappa(x)=-1\ \text{ for }x\equiv\pm8,\pm13\pmod{30},
\end{aligned}
\end{equation}
and the counts
\[
A(D)=\#\{(x,y)\in\cF(D):\kappa(x)=+1\},\qquad B(D)=\#\{(x,y)\in\cF(D):\kappa(x)=-1\},
\]
and $R(D)=A(D)+B(D)=\#\cF(D)$.
The set $\cF(D)$ is a set of representatives of the elements of norm $-D$ in $\Z[\sqrt{15}]$ modulo units and conjugation (Proposition \ref{prop:ideals}), and $\cM_0$, $\cM_1$ are the generating functions of $A-B$ (Proposition \ref{prop:bij}).

\subsection{Results}

\begin{theorem}\label{thm:master}
For $n\ge1$ and $D=60n-1$, and for $n\ge0$ and $D=60n+11$, respectively:
\[
c(\psi_0;n)\equiv H(D)+2A(D)\pmod4,\qquad c(\psi_1;n)\equiv H(D)+2B(D)\pmod4 .
\]
Equivalently,
\[
c(\psi_0;n)-c(\cM_0;n)\equiv H(D)+R(D),\qquad c(\psi_1;n)+c(\cM_1;n)\equiv H(D)+R(D)\pmod4 .
\]
\end{theorem}

So both a definite and an indefinite form enter: the class number of the forms of discriminant $-D$, and the representations of $D$ by $15y^2-x^2$. From Theorem \ref{thm:master} the coefficients can be classified modulo $4$. Write $D=D_0f^2$ with $D_0$ squarefree, and $v_p$ for the $p$-adic valuation.

\begin{theorem}\label{thm:class}
Let $(c(n),D)$ be one of: $(c(\psi_0;n),60n-1)$ with $n\ge1$; $(c(\psi_1;n),60n+11)$ with $n\ge0$; $(c(f_0;n),60n-1)$ with $n$ odd; $(c(f_1;n),60n+11)$ with $n$ even.
\begin{itemize}
\item[(1)] $c(n)$ is odd if and only if $D_0=p$ is a prime and $v_p(D)\equiv1\pmod4$. Then $p\equiv11$ or $59\pmod{60}$.
\item[(2)] $c(n)\equiv2\pmod4$ if and only if $D_0=pq$ with two primes $p\ne q$, $v_p(D)\equiv v_q(D)\equiv1\pmod4$, and either $p,q\equiv\pm7,\pm17\pmod{60}$ and $\leg pq=+1$, or $p,q\not\equiv\pm7,\pm17\pmod{60}$ and $\leg pq=-1$.
\item[(3)] In all other cases $c(n)\equiv0\pmod4$.
\end{itemize}
\end{theorem}

In (2) exactly one of $p,q$ is $\equiv1\pmod4$, so $\leg pq=\leg qp$. Part (1) is a theorem of Wang \cite[Theorems 5.1, 5.3, 5.4]{Wa}; it is proved again here (Corollary \ref{cor:parity}).

\begin{corollary}\label{cor:prog}
Let $(c(n),D)$ be as in Theorem \ref{thm:class} and let $p\ge7$ be a prime with $p\,\|\,D$, that is $v_p(D)=1$.
\begin{itemize}
\item[(a)] If $p\equiv\pm7,\pm17\pmod{60}$ and $\leg{D/p}{p}=-1$, then $c(n)\equiv0\pmod4$.
\item[(b)] If $p\not\equiv\pm7,\pm17,11,59\pmod{60}$ and $\leg{D/p}{p}=+1$, then $c(n)\equiv0\pmod4$.
\item[(c)] If $p\equiv11,59\pmod{60}$, $D/p$ is not a square, and $\leg{D/p}{p}=+1$, then $c(n)\equiv0\pmod4$.
\end{itemize}
Moreover $c(n)\equiv0\pmod4$ whenever $D_0$ has at least three prime factors or $v_\ell(D)\equiv3\pmod4$ for some prime $\ell$.
\end{corollary}

For a fixed prime $p$ the conditions of (a) and (b) hold on arithmetic progressions of $n$ modulo $p^2$, so the corollary gives congruences $c(p^2n+r)\equiv0\pmod4$ for every prime $p\ge7$ with $p\not\equiv11,59\pmod{60}$: for $\psi_0$ and for $\psi_1$ the condition $p\,\|\,D$ fixes $n$ modulo $p$, and then $\leg{D/p}p$ has the required value for $\frac{p-1}2$ classes of $n$ modulo $p^2$. For $p=7$:
\[
c(\psi_0;49n+r)\equiv0\quad(r=2,30,44),\qquad c(\psi_1;49n+r)\equiv0\quad(r=20,34,41)\pmod4 .
\]
Theorem \ref{thm:master} is proved in Section \ref{sec:proofmaster}, and Theorem \ref{thm:class} and Corollary \ref{cor:prog} in Section \ref{sec:class}.

\subsection{The functions $f_0$, $f_1$}

\begin{lemma}\label{lem:f}
$c(f_0;2m+1)=c(\psi_0;2m+1)$ and $c(f_1;2m)=c(\psi_1;2m)$ for all $m\ge0$.
\end{lemma}

\begin{proof}
With $\phi_0(q)=\sum_{n\ge0}q^{n^2}(-q;q^2)_n$, $\phi_1(q)=\sum_{n\ge0}q^{(n+1)^2}(-q;q^2)_n$, $F_0(q)=\sum_{n\ge0}q^{2n^2}/(q;q^2)_n$ and $F_1(q)=\sum_{n\ge0}q^{2n^2+2n}/(q;q^2)_{n+1}$, two of the relations of Ramanujan's last letter, proved by Watson \cite[pp.~277--279, $(\mathrm{C}_0)$, $(\mathrm{C}_1)$]{Wat}, are
\[
f_0(-q)+2F_0(q^2)-2=\phi_0(-q^2)+\psi_0(-q),\qquad f_1(-q)-2qF_1(q^2)=q^{-1}\phi_1(-q^2)+\psi_1(-q).
\]
Replacing $q$ by $-q$: $\psi_0(q)-f_0(q)=2F_0(q^2)-2-\phi_0(-q^2)$ contains only even powers of $q$, and $\psi_1(q)-f_1(q)=2qF_1(q^2)+q^{-1}\phi_1(-q^2)$ only odd powers.
\end{proof}

\section{Hecke--Rogers identities}\label{sec:hecke}

For $\alpha\in\{1,3\}$ let
\[
\cC_\alpha=\bigl\{(r,s)\in\Z^2:\ 3\,|10r+\alpha|>5\,|6s+1|\bigr\},\qquad e_\alpha(r,s)=\tfrac12\bigl(5r^2+\alpha r-3s^2-s\bigr).
\]
With $X=10r+\alpha$, $Y=6s+1$ we have
\begin{equation}\label{eq:XY}
120\,e_\alpha(r,s)=3X^2-5Y^2-(3\alpha^2-5),
\end{equation}
and on $\cC_\alpha$, $3X^2-5Y^2>\frac65X^2$ and $>\frac{10}3Y^2$. The numbers $r(5r+\alpha)$ and $s(3s+1)$ are even, so $e_\alpha$ is an integer; on $\cC_\alpha$ it is non-negative by \eqref{eq:XY}, because $3X^2-5Y^2>0$ and $|3\alpha^2-5|<120$; and it takes every value only finitely often. So the sums in the next theorem are well defined power series.

\begin{theorem}\label{thm:hecke}
\begin{align*}
\theta_4(q)\,\psi_0(q)&=\sum_{(r,s)\in\cC_1}\sgn(10r+1)\,(-1)^s\,q^{e_1(r,s)},&\cM_0(q)&=\sum_{(r,s)\in\cC_1}(-1)^{r+s}\,q^{e_1(r,s)},\\
\theta_4(q)\,\psi_1(q)&=\sum_{(r,s)\in\cC_3}\sgn(10r+3)\,(-1)^s\,q^{e_3(r,s)},&\cM_1(q)&=\sum_{(r,s)\in\cC_3}(-1)^{r+s}\,q^{e_3(r,s)}.
\end{align*}
\end{theorem}

These identities are known. Those for $\psi_0$, $\psi_1$ are due to Andrews \cite[Theorem 9]{An86}; those for $\cM_0$, $\cM_1$ are the case $k=\ell=1$ of \cite[Proposition 3.2, (3.8)]{BLR}. In the proof below each sum appears first in the form
\begin{align}
\theta_4\psi_1&=\sum_{r\ge0}q^{r(5r+3)/2}(1-q^{2r+1})\sum_{s=-r}^{r}(-1)^sq^{-s(3s+1)/2},\label{eq:half1}\\
\theta_4\psi_0&=-\sum_{r\ge1}q^{r(5r-1)/2}(1-q^{r})\sum_{s=-r}^{r-1}(-1)^sq^{-s(3s+1)/2},\label{eq:half0}
\end{align}
and the same with the factors $(-1)^r(1-q^{2r+1})$ and $(-1)^r(1+q^r)$ for $\cM_1$ and $\cM_0$. The identity \eqref{eq:half1} is \cite[(6.7)]{An86}. The identity for $\psi_0$ as it is printed in \cite[(6.3)]{An86} has $q^{2n^2+n}$ in its theta series where $q^{n^2+n}$ is correct; with this correction it is equivalent to \eqref{eq:half0}, which is the form in which Wang quotes it \cite[(5.10)]{Wa}. (See Section \ref{sec:comp} for how the printed formulas were read and tested.) We give a proof because one pair of Bailey pairs gives all four identities, and because they are the basis of everything that follows.

\subsection{Bailey pairs}
Two sequences $(\alpha_r)_{r\ge0}$, $(\beta_n)_{n\ge0}$ of rational functions of $q$ are a \emph{Bailey pair relative to $a$} \cite[(2.3) and p.~278]{An84} if
\begin{equation}\label{eq:bp}
\beta_n=\sum_{r=0}^{n}\frac{\alpha_r}{(q;q)_{n-r}\,(aq;q)_{n+r}}\qquad(n\ge0).
\end{equation}
We use two classical facts. The relation \eqref{eq:bp} can be inverted \cite[(4.1)]{An84}, \cite[(2.7)]{An86}: it holds for all $n$ if and only if $\alpha_0=\beta_0$ and
\begin{equation}\label{eq:inv}
\alpha_r=(1-aq^{2r})\sum_{j=0}^{r}\frac{(aq;q)_{r+j-1}}{(q;q)_{r-j}}\,(-1)^{r-j}\,q^{\binomtwo{r-j}}\,\beta_j\qquad(r\ge1).
\end{equation}
And Bailey's lemma in the form \cite[(5.2.2)]{AB2} (the finite form is \cite[(2.4)]{An84}), with one of its two parameters sent to infinity, $(\rho_2;q)_n\rho_2^{-n}\to(-1)^nq^{\binomtwo n}$: for a Bailey pair relative to $a$,
\begin{equation}\label{eq:bl}
\sum_{n\ge0}(\rho;q)_n\,(-1)^nq^{\binomtwo n}\Bigl(\frac{aq}\rho\Bigr)^n\beta_n=\frac{(aq/\rho;q)_\infty}{(aq;q)_\infty}\sum_{r\ge0}\frac{(\rho;q)_r}{(aq/\rho;q)_r}\,(-1)^rq^{\binomtwo r}\Bigl(\frac{aq}\rho\Bigr)^r\alpha_r .
\end{equation}
For $a\in\{1,q\}$ and the pairs below this is an identity between power series in $q$ whose coefficients are Laurent polynomials in $\rho$.

\begin{lemma}\label{lem:pairs}
Let
\begin{align*}
\alpha^{(1)}_r&=q^{2r^2+r}\,\frac{1-q^{2r+1}}{1-q}\sum_{s=-r}^{r}(-1)^sq^{-s(3s+1)/2}&&(r\ge0),\\
\alpha^{(0)}_r&=-q^{2r^2-r}(1-q^{2r})\sum_{s=-r}^{r-1}(-1)^sq^{-s(3s+1)/2}&&(r\ge1),
\end{align*}
and $\alpha^{(0)}_0=0$. Then $(\alpha^{(1)}_r)$ and $\beta_n=1$ $(n\ge0)$ are a Bailey pair relative to $a=q$, and $(\alpha^{(0)}_r)$ and $\beta_0=0$, $\beta_n=1$ $(n\ge1)$ are a Bailey pair relative to $a=1$.
\end{lemma}

\begin{proof}
For integers $N\ge M\ge0$ let
\[
W(N,M)=\sum_{k=0}^{M}(-1)^kq^{\binomtwo k}\,\frac{(q;q)_{N-k}}{(q;q)_k},
\]
and $S_r=W(2r,r)$ for $r\ge0$, $T_r=W(2r-1,r-1)$ for $r\ge1$.
By \eqref{eq:inv} with $a=q$, $\beta_j=1$, where $(q^2;q)_{r+j-1}=(q;q)_{r+j}/(1-q)$, and with $k=r-j$, the first statement is $\alpha^{(1)}_r=\frac{1-q^{2r+1}}{1-q}S_r$; for $r=0$ both sides are $1$. By \eqref{eq:inv} with $a=1$, $\beta_0=0$, $\beta_j=1$ $(j\ge1)$, the second is $\alpha^{(0)}_r=(1-q^{2r})T_r$ for $r\ge1$. So we have to show
\begin{equation}\label{eq:ST}
S_r=q^{2r^2+r}\sum_{s=-r}^{r}(-1)^sq^{-s(3s+1)/2},\qquad T_r=-q^{2r^2-r}\sum_{s=-r}^{r-1}(-1)^sq^{-s(3s+1)/2}.
\end{equation}

\emph{A recurrence.} For $1\le M\le N-1$,
\begin{equation}\label{eq:dagger}
W(N,M)+q^NW(N-1,M)=W(N-1,M)+q^{N-1}W(N-2,M-1).
\end{equation}
Indeed, $(q;q)_{N-k}=(1-q^{N-k})(q;q)_{N-1-k}$ and $(1-q^{N-k})+q^N=1-q^{N-k}(1-q^k)$, so the left side is $W(N-1,M)-\sum_{k=1}^{M}(-1)^kq^{\binomtwo k+N-k}(q;q)_{N-1-k}/(q;q)_{k-1}$, and with $k=m+1$ and $\binomtwo{m+1}-m=\binomtwo m$ the last sum is $-q^{N-1}W(N-2,M-1)$.

\emph{Two coupled relations.} For $r\ge1$,
\begin{equation}\label{eq:coupled}
T_r+q^{2r-1}S_{r-1}=-(-1)^rq^{\binomtwo r},\qquad S_r+q^{2r}T_r=(-1)^rq^{\binomtwo{r+1}}.
\end{equation}
For $r=1$: $S_0=1$, $T_1=1-q$, $S_1=(1-q)(1-q^2)-1$, and both relations hold. Let $r\ge2$. By \eqref{eq:dagger} at $(N,M)=(2r-1,r-1)$, $T_r+q^{2r-1}S_{r-1}=S_{r-1}+q^{2r-2}T_{r-1}$, which is $(-1)^{r-1}q^{\binomtwo r}$ by the second relation for $r-1$. By \eqref{eq:dagger} at $(N,M)=(2r,r-1)$, with $W(2r,r-1)=S_r-(-1)^rq^{\binomtwo r}$ and $W(2r-2,r-2)=S_{r-1}-(-1)^{r-1}q^{\binomtwo{r-1}}$,
\[
S_r+q^{2r}T_r=(-1)^rq^{\binomtwo r}+\bigl(T_r+q^{2r-1}S_{r-1}\bigr)+(-1)^rq^{2r-1+\binomtwo{r-1}}=(-1)^rq^{\binomtwo{r+1}} .
\]

\emph{The closed forms.} \eqref{eq:ST} holds for $S_0$. If it holds for $S_{r-1}$, the first relation of \eqref{eq:coupled} gives $T_r=-q^{2r^2-r}\sum_{s=-r+1}^{r-1}(-1)^sq^{-s(3s+1)/2}-(-1)^rq^{\binomtwo r}$, and the last term is the term $s=-r$ of \eqref{eq:ST}, because $2r^2-r-r(3r-1)/2=\binomtwo r$. Then the second relation gives $S_r=(-1)^rq^{\binomtwo{r+1}}+q^{2r^2+r}\sum_{s=-r}^{r-1}(-1)^sq^{-s(3s+1)/2}$, and the first term is the term $s=r$, because $2r^2+r-r(3r+1)/2=\binomtwo{r+1}$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:hecke}}
We apply \eqref{eq:bl} four times.

\emph{$\psi_1$: the first pair, $a=q$, $\rho=-q$.} The left side is $\sum_n(-q;q)_nq^{\binomtwo{n+1}}=\psi_1$; the factor in front of the sum is $(-q;q)_\infty/(q^2;q)_\infty=(1-q)/\theta_4$; and $(\rho;q)_r/(aq/\rho;q)_r=1$. Since $\binomtwo{r+1}+2r^2+r=r(5r+3)/2$, this is \eqref{eq:half1}. The terms with $1$ are the terms of the sum over $\cC_3$ with $r\ge0$, and the terms with $-q^{2r+1}$ those at $r'=-(r+1)$: $e_3(r',s)=e_3(r,s)+2r+1$ and $\sgn(10r'+3)=-1$. For $r\ge0$ the condition $3(10r+3)>5|6s+1|$ is $-r\le s\le r$, and so is $3(10r+7)>5|6s+1|$.

\emph{$\cM_1$: the first pair, $a=q$, $\rho=q$.} The left side is $\cM_1$, the factor is $(q;q)_\infty/(q^2;q)_\infty=1-q$, and the terms are those of \eqref{eq:half1} with $(-1)^r$. Since $(-1)^r=(-1)^{r'+1}$ for $r'=-(r+1)$, both kinds of terms have the sign $(-1)^{r+s}$ in the coordinates of $\cC_3$.

\emph{$\psi_0$: the second pair, $a=1$, $\rho=-1$.} Since $(-1;q)_n=2(-q;q)_{n-1}$ for $n\ge1$, the left side is $2\psi_0$; the factor is $(-q;q)_\infty/(q;q)_\infty=1/\theta_4$; and $(-1;q)_r/(-q;q)_r=2/(1+q^r)$ for $r\ge1$. With $\binomtwo{r+1}+2r^2-r=r(5r-1)/2$ this is \eqref{eq:half0}. The terms with $+q^r$ are those of the sum over $\cC_1$ at $r\ge1$, since $e_1(r,s)=e_1(-r,s)+r$, and the terms with $-1$ those at $-r$, with $\sgn(-10r+1)=-1$. For $r\ge1$ both conditions $3(10r\pm1)>5|6s+1|$ are $-r\le s\le r-1$, and there is no point of $\cC_1$ with $r=0$.

\emph{$\cM_0$: the second pair, $a=1$, $\rho\to1$.} Since $\alpha^{(0)}_0=\beta_0=0$, every term of \eqref{eq:bl} is divisible by $1-\rho$. Dividing by $1-\rho$ and then putting $\rho=1$: on the left $(\rho;q)_n/(1-\rho)$ becomes $(q;q)_{n-1}$, and the left side is $\sum_{n\ge1}(-1)^nq^{\binomtwo{n+1}}(q;q)_{n-1}=-\cM_0$; the factor is $1$; and $(\rho;q)_r/((1-\rho)(q/\rho;q)_r)$ becomes $1/(1-q^r)$. So
\[
\cM_0=\sum_{r\ge1}(-1)^rq^{r(5r-1)/2}(1+q^r)\sum_{s=-r}^{r-1}(-1)^sq^{-s(3s+1)/2},
\]
and both kinds of terms have the sign $(-1)^{r+s}$ in the coordinates of $\cC_1$. \qed

\section{The form $15y^2-x^2$ and the two series $\cM_0$, $\cM_1$}\label{sec:indef}

In this section $(\alpha,D)=(1,60n-1)$ with $n\ge1$ or $(\alpha,D)=(3,60n+11)$ with $n\ge0$. By \eqref{eq:XY}, a point $(r,s)\in\cC_\alpha$ has $e_\alpha(r,s)=n$ if and only if $3X^2-5Y^2=2D$.

\begin{proposition}\label{prop:bij}
The map
\[
(r,s)\longmapsto(x,y)=\Bigl(\frac{3|X|-5|Y|}2,\ \frac{|X|-|Y|}2\Bigr),\qquad X=10r+\alpha,\quad Y=6s+1,
\]
is a bijection from $\{(r,s)\in\cC_\alpha:e_\alpha(r,s)=n\}$ onto $\cF(D)$. Under it $|X|=5y-x$, $|Y|=3y-x$ and
\begin{equation}\label{eq:sign}
(-1)^{r+s}=\kappa(x).
\end{equation}
Consequently $c(\cM_0;n)=A(D)-B(D)$ for $D=60n-1$, $n\ge1$, and $c(\cM_1;n)=A(D)-B(D)$ for $D=60n+11$, $n\ge0$.
\end{proposition}

\begin{proof}
$X$ and $Y$ are odd, so $x,y$ are integers; $3y-x=|Y|>0$ and $2x=3|X|-5|Y|>0$, so $0<x<3y$; and $15y^2-x^2=\frac14\bigl(15(|X|-|Y|)^2-(3|X|-5|Y|)^2\bigr)=\frac12(3X^2-5Y^2)=D$. Conversely let $(x,y)\in\cF(D)$ and $\tilde X=5y-x$, $\tilde Y=3y-x$. Exactly one of $x,y$ is even, so $\tilde X,\tilde Y$ are odd; they are positive, $3\tilde X-5\tilde Y=2x>0$ and $3\tilde X^2-5\tilde Y^2=2D$. Modulo $3$ this gives $\tilde Y^2\equiv1$, so there is exactly one sign $\eps_Y$ with $\eps_Y\tilde Y\equiv1\pmod6$; modulo $5$ it gives $3\tilde X^2\equiv2D\equiv3\alpha^2$, so there is exactly one sign $\eps_X$ with $\eps_X\tilde X\equiv\alpha\pmod{10}$. So $(x,y)$ comes from exactly one point $(r,s)$, with $X=\eps_X\tilde X$, $Y=\eps_Y\tilde Y$.

For the sign: $X\equiv2r+\alpha$ and $Y\equiv2s+1\pmod4$, so $2(r+s)\equiv X+Y-\alpha-1\pmod4$. If $\eps_X=\eps_Y$, then $X+Y=\pm(8y-2x)\equiv2x\pmod4$; if $\eps_X\ne\eps_Y$, then $X+Y=\pm2y\equiv2x+2\pmod4$, because $y\equiv x+1\pmod2$. Hence
\[
(-1)^{r+s}=(-1)^{x+\frac{\alpha+1}2+[\eps_X\ne\eps_Y]} .
\]
Because $y\equiv x+1\pmod2$, $\tilde X\equiv4x+5\pmod{10}$ and $\tilde Y\equiv2x+3\pmod6$, so the two signs depend on $x$ modulo $30$ only, and both change when $x$ is replaced by $-x$. The values are
\begin{center}
\begin{tabular}{c|cccc|cccc}
 & \multicolumn{4}{c|}{$\alpha=1$} & \multicolumn{4}{c}{$\alpha=3$}\\
$x\bmod30$ & $\pm1$ & $\pm4$ & $\pm11$ & $\pm14$ & $\pm2$ & $\pm7$ & $\pm8$ & $\pm13$\\\hline
$\eps_X\eps_Y$ & $+$ & $-$ & $-$ & $+$ & $+$ & $-$ & $-$ & $+$\\
$(-1)^{r+s}$ & $+$ & $+$ & $-$ & $-$ & $+$ & $+$ & $-$ & $-$
\end{tabular}
\end{center}
which is \eqref{eq:sign}. The last statement follows with Theorem \ref{thm:hecke}.
\end{proof}

\begin{proposition}\label{prop:ideals}
Let $\chi_{60}$ be the Kronecker symbol of the discriminant $60$, so $\chi_{60}(d)=\leg{15}d$ for odd $d>0$. Then
\[
R(D)=\frac12\sum_{d\mid D}\chi_{60}(d).
\]
\end{proposition}

\begin{proof}
Let $\cO=\Z[\sqrt{15}]$, the ring of integers of $\Q(\sqrt{15})$, of discriminant $60$. Its unit group is $\{\pm\eps^k\}$ with $\eps=4+\sqrt{15}$ of norm $+1$; there is no unit of norm $-1$, since $u^2-15v^2=-1$ is impossible modulo $3$. The class number is $2$: by Minkowski's bound, $\frac12\sqrt{60}<4$, the class group is generated by the primes $\fp_2=(2,1+\sqrt{15})$ and $\fp_3=(3,\sqrt{15})$ above $2$ and $3$; $\fp_2^2=(2)$, $\fp_2\fp_3=(3+\sqrt{15})$; and $\fp_2$ is not principal, since $u^2-15v^2=\pm2$ is impossible modulo $5$.

Let $\fa$ be an ideal of $\cO$ of norm $D$. If $\fa$ were not principal, $\fa\fp_2=(u+v\sqrt{15})$ would be, with $u^2-15v^2=\pm2D\equiv\pm2\pmod5$, which is impossible. So $\fa=(x+y\sqrt{15})$ with $x^2-15y^2=\pm D$, and the sign is $-$, because $x^2-15y^2\equiv x^2+y^2\not\equiv3\pmod4$. The generators of $\fa$ are $\pm\eps^k(x+y\sqrt{15})$. An element $\beta=x+y\sqrt{15}$ of norm $-D$ and its conjugate $\beta'$ have opposite signs; exactly one of $\pm\beta$ has $y>0$, that is $\beta>0>\beta'$, and this is preserved by $\eps$. On these elements $\eps$ acts on $t=x/y\in(-\sqrt{15},\sqrt{15})$ by the increasing map $t\mapsto(4t+15)/(t+4)$, which sends $-3$ to $3$. The values $t=\pm3$ do not occur, since $6y^2=D$ is impossible for odd $D$, and $t=0$ does not occur, since $15\nmid D$. So every ideal of norm $D$ has exactly one generator $x+y\sqrt{15}$ with $y>0$ and $-3y<x<3y$, $x\ne0$. The conjugate ideal has the generator $-x+y\sqrt{15}$, and it is a different ideal. So $\cF(D)$ contains the generator of exactly one ideal out of each pair $\{\fa,\fa'\}$, and $R(D)$ is half the number of ideals of norm $D$. That number is $\sum_{d\mid D}\chi_{60}(d)$, since $D$ is prime to the discriminant.
\end{proof}

\begin{corollary}[Wang]\label{cor:parity}
$c(\psi_0;n)\equiv R(60n-1)$ and $c(\psi_1;n)\equiv R(60n+11)\pmod2$. The coefficient is odd if and only if $D=p^{4a+1}m^2$ with a prime $p\nmid m$ and $a\ge0$; then $p\equiv11$ or $59\pmod{60}$. The same holds for $c(f_0;n)$ with $n$ odd and for $c(f_1;n)$ with $n$ even.
\end{corollary}

\begin{proof}
By \eqref{eq:mod2} and Proposition \ref{prop:bij}, $c(\psi_i;n)\equiv A(D)-B(D)\equiv R(D)\pmod2$. The number of ideals of norm $D$ is $\prod_{p^e\|D}N(p^e)$ with $N(p^e)=e+1$ if $\chi_{60}(p)=1$, and $N(p^e)=1$ or $0$ for $e$ even or odd if $\chi_{60}(p)=-1$. So $R(D)$ is odd if and only if exactly one factor is $\equiv2\pmod4$ and the others are odd: $D=p^{4a+1}m^2$ with $p\nmid m$ and $\chi_{60}(p)=1$. For such $D$ the condition $\chi_{60}(p)=1$ holds by itself: $m$ is prime to $60$, so $m^2\equiv1$ or $49$ and $p^{4a}\equiv1\pmod{60}$, hence $p\equiv D$ or $49D$, that is $p\equiv11$ or $59\pmod{60}$, and $\chi_{60}(11)=\chi_{60}(59)=1$. The statement for $f_0$, $f_1$ follows with Lemma \ref{lem:f}.
\end{proof}

This is the content of \cite[Theorems 5.1, 5.3, 5.4]{Wa}. Wang also starts from Andrews's identities and counts in $\Z[\sqrt{15}]$ \cite[(5.13), (5.18)]{Wa}; the series $\cM_0$, $\cM_1$ do not occur there. The two forms of Theorem \ref{thm:master} are equivalent by Proposition \ref{prop:bij}: $2A=R+(A-B)$ and $2B=R-(A-B)$.

\section{A class number relation}\label{sec:cnr}

The set $\cF(D)$ of Section \ref{sec:results} is defined for every positive integer $D$.

\begin{theorem}\label{thm:cnr}
For every positive integer $D$ with $D\equiv3\pmod4$ and $D\equiv\pm1\pmod5$,
\[
\sum_{y\in\Z}(-1)^y\,H(D-15y^2)=\sum_{(x,y)\in\cF(D)}(-1)^{y-1}\,(3y-x).
\]
\end{theorem}

Relations between sums of class numbers $H(D-Ny^2)$ and sums over an indefinite form go back to Kronecker and Hurwitz for $N=1$, where the other side is a divisor sum. Mertens proved that such relations exist for every mock modular form of weight $\frac32$ with a theta function as shadow, multiplied by a theta function of weight $\frac12$ \cite[Theorem 5.4]{Me}; there the right side is an infinite sum over all representations, of terms like $\sqrt{15}\,|y|-|x|$. Theorem \ref{thm:cnr} is an instance of this kind, with the right side as a finite sum (Remark \ref{rem:orbit}); we did not find it in the literature. The proof below does not use holomorphic projection: the non-holomorphic part of the class number generating function is cancelled by an indefinite theta series, in the way of Zwegers \cite{Zw}.

Throughout this section $\tau=u+iv$ is in the upper half-plane, $q=e^{2\pi i\tau}$, $\theta(\tau)=\sum_{n\in\Z}q^{n^2}$, and $\chi_{60}$ is the character of Proposition \ref{prop:ideals}, so that $\theta_4(q^{15})$ is written $\theta_4(15\tau)$.

\subsection{Zagier's completion}
Let $\mathcal H(\tau)=\sum_{n\ge0}H(n)q^n$ and
\begin{equation}\label{eq:Hhat}
\widehat{\mathcal H}(\tau)=\mathcal H(\tau)+\frac1{16\pi\sqrt v}\sum_{x\in\Z}\beta(4\pi x^2v)\,q^{-x^2},\qquad\beta(t)=\int_1^\infty w^{-3/2}e^{-tw}\,dw .
\end{equation}
By a theorem of Zagier \cite[Chapter 2, Theorem 2]{HZ}, $\widehat{\mathcal H}$ transforms under $\Gamma_0(4)$ like $\theta^3$: for $\gamma=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\Gamma_0(4)$, $\widehat{\mathcal H}(\gamma\tau)=j(\gamma,\tau)^3\,\widehat{\mathcal H}(\tau)$ with $j(\gamma,\tau)=\theta(\gamma\tau)/\theta(\tau)$, and $j(\gamma,\tau)^4=(c\tau+d)^2$.

\begin{lemma}\label{lem:G}
$G(\tau)=\theta_4(15\tau)\,\widehat{\mathcal H}(\tau)$ satisfies $G(\gamma\tau)=\chi_{60}(d)\,(c\tau+d)^2\,G(\tau)$ for all $\gamma\in\Gamma_0(240)$.
\end{lemma}

\begin{proof}
$\theta_4(15\tau)=2\theta(60\tau)-\theta(15\tau)$. Let $M\in\{15,60\}$ and $\gamma\in\Gamma_0(240)$. Then $M\gamma\tau=\gamma_M(M\tau)$ with $\gamma_M=\bigl(\begin{smallmatrix}a&Mb\\c/M&d\end{smallmatrix}\bigr)\in\Gamma_0(4)$, so $\theta(M\gamma\tau)=j(\gamma_M,M\tau)\,\theta(M\tau)$. By the classical formula $j(\gamma,\tau)=\bigl(\frac cd\bigr)\eps_d^{-1}(c\tau+d)^{1/2}$ for the theta multiplier, $j(\gamma_M,M\tau)=\bigl(\frac Md\bigr)\,j(\gamma,\tau)$, and $\bigl(\frac{15}d\bigr)=\bigl(\frac{60}d\bigr)=\chi_{60}(d)$ for odd $d$. Hence $\theta_4(15\gamma\tau)=\chi_{60}(d)\,j(\gamma,\tau)\,\theta_4(15\tau)$, and $G(\gamma\tau)=\chi_{60}(d)\,j(\gamma,\tau)^4\,G(\tau)$.
\end{proof}

\subsection{An indefinite theta series of weight $2$}
Let $E(z)=2\int_0^ze^{-\pi t^2}dt$, an odd function with $|E(z)-\sgn z|\le e^{-\pi z^2}$, and for $(x,y)\in\R^2$
\begin{equation}\label{eq:P}
P(x,y)=\tfrac14\,(x-4y)\bigl[E(2x)+E(30y-8x)\bigr]+\frac1{8\pi}\,e^{-4\pi x^2}.
\end{equation}
We define
\begin{align}
\widehat N(\tau)&=v^{-1/2}\sum_{(x,y)\in\Z^2}(-1)^y\,P(x\sqrt v,y\sqrt v)\,q^{15y^2-x^2},\label{eq:Nhat}\\
N^+(\tau)&=\frac14\sum_{(x,y)\in\Z^2}(-1)^y\,\bigl[\sgn x+\sgn(15y-4x)\bigr]\,(x-4y)\,q^{15y^2-x^2}=\sum_{D\ge1}n^+(D)\,q^D,\label{eq:Nplus}
\end{align}
with $\sgn0=0$. In \eqref{eq:Nplus} a term is not zero only if $x$ and $15y-4x$ do not have opposite signs; then $15y^2-x^2\ge\frac{15}{16}y^2$ and $|x|\le\frac{15}4|y|$, so $N^+$ is a power series in $q$ whose coefficients are finite sums. The quadratic form is $Q(x,y)=15y^2-x^2$, of signature $(1,1)$; the two linear forms $2x$ and $30y-8x$ are $-B(c_1,\cdot)$ and $B(c_2,\cdot)$ for the vectors $c_1=(1,0)$ and $c_2=(4,1)$ of $Q$-norm $-1$, where $B$ is the bilinear form of $Q$ and $c_2$ is the image of $c_1$ under the unit $\eps=4+\sqrt{15}$; and $x-4y$ is proportional to $B(\cdot,w)$ for $w=(15,4)$, which is orthogonal to $c_2$.

\begin{lemma}\label{lem:Nhat}
\begin{itemize}
\item[(a)] The series \eqref{eq:Nhat} converges absolutely and locally uniformly, and there are constants $C,c>0$ with $|P(X)|\,e^{-2\pi Q(X)}\le C\,(1+|X|)\,e^{-c|X|^2}$ for $X\in\R^2$; the same holds for the derivatives of $P$.
\item[(b)] $\widehat N(\tau)=N^+(\tau)+\theta_4(15\tau)\bigl(\widehat{\mathcal H}(\tau)-\mathcal H(\tau)\bigr)$.
\item[(c)] If $D\equiv3\pmod4$ and $5\nmid D$, then $n^+(D)=\sum_{(x,y)\in\cF(D)}(-1)^{y-1}(3y-x)$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) If $x\ge0$ and $30y-8x\ge0$, or both are $\le0$, then $y^2\ge\frac{16}{225}x^2$, so $Q(X)\ge\frac1{20}|X|^2$, and the bracket in \eqref{eq:P} is at most $2$ in absolute value. If $x\ge0\ge30y-8x$, the bracket is $-(1-E(2x))+(1-E(8x-30y))$, at most $e^{-4\pi x^2}+e^{-\pi(30y-8x)^2}$ in absolute value; and
\[
4x^2+2Q(X)=2x^2+30y^2,\qquad(30y-8x)^2+2Q(X)=62x^2-480xy+930y^2
\]
are positive definite (the second has the discriminant $-240$). The case $x\le0\le30y-8x$ follows by $X\mapsto-X$. The derivatives of $P$ are sums of terms of the same kinds. The convergence follows, since the general term of \eqref{eq:Nhat} is $v^{-1/2}(P\,e^{-2\pi Q})(X\sqrt v)$ times a number of absolute value $1$.

(b) $\widehat N-N^+$ is the sum of three series,
\begin{gather*}
S_1=\tfrac14\sum(-1)^y(x-4y)\bigl[E(2x\sqrt v)-\sgn x\bigr]q^{Q},\qquad S_3=\sum(-1)^y\,\frac{e^{-4\pi x^2v}}{8\pi\sqrt v}\,q^{Q},\\
S_2=\tfrac14\sum(-1)^y(x-4y)\bigl[E((30y-8x)\sqrt v)-\sgn(30y-8x)\bigr]q^{Q},
\end{gather*}
over $(x,y)\in\Z^2$, each absolutely convergent by the two identities in (a). In $S_2$ put $(x,y)=(4x'+15y',x'+4y')$, a bijection of $\Z^2$ that preserves $Q$: then $30y-8x=-2x'$, $x-4y=-y'$ and $(-1)^y=(-1)^{x'}$, so the terms with $y'$ and $-y'$ cancel, and $S_2=0$. In $S_1$ the part with $-4y$ is $0$ for the same reason. What remains of $S_1+S_3$ is
\[
\theta_4(15\tau)\sum_{x\in\Z}\Bigl\{\tfrac14\,x\,\bigl[E(2x\sqrt v)-\sgn x\bigr]+\frac{e^{-4\pi x^2v}}{8\pi\sqrt v}\Bigr\}q^{-x^2},
\]
and the bracket $\{\ \}$ is $\beta(4\pi x^2v)/(16\pi\sqrt v)$: an integration by parts in \eqref{eq:Hhat} gives $\beta(t)=2e^{-t}-2\sqrt{\pi t}\,\bigl(1-E(\sqrt{t/\pi})\bigr)$.

(c) The terms of \eqref{eq:Nplus} with $x=0$ or $15y=4x$ have $15y^2-x^2\in\{15y^2,15k^2\}$, a multiple of $5$. For the other terms $x$ and $15y-4x$ have the same sign, and the terms at $(x,y)$ and $(-x,-y)$ are equal; so
\[
n^+(D)=\sum_{\substack{15y^2-x^2=D\\y>0,\ 0<x<15y/4}}(-1)^y\,(x-4y).
\]
The points with $0<x<3y$ are those of $\cF(D)$; $x=3y$ does not occur, since $D$ is odd. The points with $3y<x<\frac{15}4y$ are the points $(x_1,y_1)=(15y_0-4x_0,\,4y_0-x_0)$ with $(x_0,y_0)\in\cF(D)$, the images of $(-x_0,y_0)$ under $\eps$. For them $x_1-4y_1=-y_0$ and $(-1)^{y_1}=(-1)^{x_0}=-(-1)^{y_0}$, because $D\equiv3\pmod4$ makes $x_0+y_0$ odd. So the two points together contribute $(-1)^{y_0}(x_0-4y_0)+(-1)^{y_0}y_0=(-1)^{y_0-1}(3y_0-x_0)$.
\end{proof}

\begin{proposition}\label{prop:Nmod}
$\widehat N(\gamma\tau)=\chi_{60}(d)\,(c\tau+d)^2\,\widehat N(\tau)$ for all $\gamma\in\Gamma_0(240)$.
\end{proposition}

\begin{proof}
We use the theorem of Vignéras \cite{Vi}, \cite{Vi2}. Let $L\subset\R^2$ be a lattice on which $Q$ takes integer values, $A_L$ the Gram matrix of the bilinear form $Q(X+Y)-Q(X)-Q(Y)$ in a basis of $L$, $N_L$ the level of $L$ (the least $N\ge1$ for which $N\!A_L^{-1}$ is integral with even diagonal) and $\Delta_L=-\det A_L$ its discriminant; and let $p$ be a function on $\R^2$ such that $p\,e^{-2\pi Q}$ and its derivatives of order at most $2$, multiplied by polynomials of degree at most $2$, are integrable and square integrable, and such that
\begin{equation}\label{eq:Vig}
\bigl(x\partial_x+y\partial_y-\lambda\bigr)p=\frac1{4\pi}\Bigl(\frac1{30}\,\partial_y^2-\frac12\,\partial_x^2\Bigr)p
\end{equation}
(the operator on the right is the Laplacian of $Q$). Then $\Theta_L(\tau)=v^{-\lambda/2}\sum_{X\in L}p(X\sqrt v)\,q^{Q(X)}$ satisfies $\Theta_L(\gamma\tau)=\chi_L(d)(c\tau+d)^{\lambda+1}\Theta_L(\tau)$ for $\gamma\in\Gamma_0(N_L)$, where $\chi_L=\bigl(\frac{\Delta_L}\cdot\bigr)$. We have read the theorem in the summary \cite{Vi2} and not in \cite{Vi}; the summary speaks of the level and the discriminant of $Q$ on $L$ and refers for the two definitions to another text, which we have not seen. The definitions above are those of Richter \cite[p.~703]{Ri}, who proves the law on $\Gamma_0(N_L)$ with the character $\bigl(\frac{\Delta_L}\cdot\bigr)$ for the theta series of an indefinite form whose kernel is the Gaussian of a majorant \cite[Theorem 2 and (13)]{Ri}; for positive definite forms with spherical polynomials it is Schoeneberg's \cite[(16)]{Sch}. (The vector-valued statements for the full modular group, which need no level, are \cite[Theorem 2.1]{ABMP} and \cite[Theorem 1.1]{WR}.)

\emph{The equation for $P$, with $\lambda=1$.} Write $\mathfrak D$ for the difference of the two sides of \eqref{eq:Vig} with $\lambda=1$, and $\langle f,g\rangle=\frac1{30}f_yg_y-\frac12f_xg_x$. For linear forms $\ell$, $b$ we have $(x\partial_x+y\partial_y-1)(\ell\,E(b))=\ell\,b\,E'(b)$ and, with $E''(z)=-2\pi zE'(z)$, the Laplacian of $\ell\,E(b)$ is $2\langle\ell,b\rangle E'(b)-2\pi\langle b,b\rangle\,\ell\,b\,E'(b)$. Both $b=2x$ and $b=30y-8x$ have $\langle b,b\rangle=-2$, so
\[
\mathfrak D\bigl(\ell\,E(b)\bigr)=-\frac1{2\pi}\,\langle\ell,b\rangle\,E'(b),\qquad E'(z)=2e^{-\pi z^2}.
\]
For $\ell=\frac14(x-4y)$: $\langle\ell,2x\rangle=-\frac14$ and $\langle\ell,30y-8x\rangle=-1+1=0$. So $\mathfrak D$ of the first term of \eqref{eq:P} is $\frac1{4\pi}e^{-4\pi x^2}$. And for $g=\frac1{8\pi}e^{-4\pi x^2}$: $(x\partial_x-1)g=(-8\pi x^2-1)g$ and $\frac1{8\pi}\partial_x^2g=(8\pi x^2-1)g$, so $\mathfrak Dg=-2g$. Hence $\mathfrak DP=0$. The integrability is Lemma \ref{lem:Nhat} (a).

\emph{The lattices.} $(-1)^y=2\cdot[y\text{ even}]-1$, so $\widehat N=2\,\Theta_{L_2}-\Theta_{L_1}$ with $p=P$, $L_1=\Z^2$ and $L_2=\{(x,y)\in\Z^2:y\text{ even}\}$. On $L_1$ the form has the Gram matrix $\mathrm{diag}(-2,30)$, level $60$ and character $\bigl(\frac{60}\cdot\bigr)$; on $L_2$, in the coordinates $(x,y/2)$, it is $60y'^2-x^2$ with the Gram matrix $\mathrm{diag}(-2,120)$, level $240$ and character $\bigl(\frac{240}\cdot\bigr)$. Both characters are $\chi_{60}$ on integers prime to $240$.
\end{proof}

The law of Proposition \ref{prop:Nmod} is also proved from first principles in the formalisation (Section \ref{sec:comp}), and we tested it numerically for three matrices $\gamma$.

\begin{proposition}\label{prop:F}
$F=G-\widehat N$ is a holomorphic modular form of weight $2$ on $\Gamma_0(240)$ with the character $\chi_{60}$, and
\[
F(\tau)=\theta_4(15\tau)\,\mathcal H(\tau)-N^+(\tau)=\sum_{D\ge0}a(D)\,q^D,\qquad a(D)=\sum_{y\in\Z}(-1)^yH(D-15y^2)-n^+(D).
\]
\end{proposition}

\begin{proof}
The formula for $F$ is Lemma \ref{lem:Nhat} (b); so $F$ is holomorphic in the upper half-plane, and it has the transformation law by Lemma \ref{lem:G} and Proposition \ref{prop:Nmod}. Its coefficients are bounded by a power of $D$: $H(n)$ is at most the number of triples $(a,b,c)$ with $|b|\le a\le c$ and $4ac-b^2=n$, and $|n^+(D)|$ is at most a sum of $|x-4y|\le8|y|$ over $|y|\le\sqrt{16D/15}$ and two values of $x$. Hence $|F(\tau)|\le C\,v^{-A}$ for $v\le1$, with constants $C$, $A$, uniformly in $u$. For $\sigma\in\mathrm{SL}_2(\Z)$ with lower row $(c',d')$, $c'\ne0$, the function $(c'\tau+d')^{-2}F(\sigma\tau)$ is then $O(v^{A})$ for $v\to\infty$ with $u$ bounded, so its expansion at infinity has no negative exponents: $F$ is holomorphic at all cusps.
\end{proof}

\subsection{Two projections}

\begin{lemma}\label{lem:proj}
Let $F=\sum_{D\ge0}a(D)q^D$ be a modular form of weight $2$ on $\Gamma_0(240)$ with the character $\chi_{60}$. Then
\[
h(\tau)=\sum_{\substack{D\equiv3\ (\mathrm{mod}\ 4)\\D\equiv\pm1\ (\mathrm{mod}\ 5)}}a(D)\,q^D
\]
is a modular form of weight $2$ on $\Gamma_0(1200)$ with the character $\chi_{60}$.
\end{lemma}

\begin{proof}
Let $g(\tau)=\frac14\sum_{j=0}^3i^{\,j}F(\tau+\frac j4)=\sum_{D\equiv3\,(4)}a(D)q^D$. For $\gamma\in\Gamma_0(240)$ and $T^s=\bigl(\begin{smallmatrix}1&s\\0&1\end{smallmatrix}\bigr)$,
\[
T^{j/4}\,\gamma\,T^{-j/4}=\begin{pmatrix}a+cj/4&b+(d-a)j/4-cj^2/16\\c&d-cj/4\end{pmatrix}
\]
is in $\Gamma_0(240)$: $16\mid c$, and $ad\equiv1\pmod8$ gives $a\equiv d\pmod8$. Its lower right entry is $\equiv d\pmod{60}$. So $F(\gamma\tau+\frac j4)=\chi_{60}(d)(c\tau+d)^2F(\tau+\frac j4)$ for every $j$, and $g$ has the transformation law of $F$.

With $\zeta=e^{2\pi i/5}$, $h(\tau)=\frac15\sum_{k=0}^4(\zeta^k+\zeta^{-k})\,g(\tau+\frac k5)$. Let $\gamma\in\Gamma_0(1200)$ and $k'\equiv d^2k\pmod5$. Then
\[
T^{k/5}\,\gamma\,T^{-k'/5}=\begin{pmatrix}a+ck/5&b+(dk-ak')/5-ckk'/25\\c&d-ck'/5\end{pmatrix}
\]
is in $\Gamma_0(240)$: $25\mid c$, $dk-ak'\equiv dk(1-ad)\equiv0\pmod5$, and the lower right entry is $\equiv d\pmod{60}$. So $g(\gamma\tau+\frac k5)=\chi_{60}(d)(c\tau+d)^2g(\tau+\frac{k'}5)$. Since $d^2\equiv\pm1\pmod5$, $k'\equiv\pm k$, and the weights $\zeta^k+\zeta^{-k}$ are even in $k$; so $h(\gamma\tau)=\chi_{60}(d)(c\tau+d)^2h(\tau)$. The coefficients of $h$ are among those of $F$, so $h$ is holomorphic at the cusps by the argument in the proof of Proposition \ref{prop:F}.
\end{proof}

\subsection{Proof of Theorem \ref{thm:cnr}}
Let $F$ be the form of Proposition \ref{prop:F} and $h$ its projection by Lemma \ref{lem:proj}. By Lemma \ref{lem:Nhat} (c), for $D\equiv3\pmod4$, $D\equiv\pm1\pmod5$ the coefficient $a(D)$ is the difference of the two sides of Theorem \ref{thm:cnr}. The square $h^2$ is a modular form of weight $4$ on $\Gamma_0(1200)$ with trivial character. The index of $\Gamma_0(1200)$ in $\mathrm{SL}_2(\Z)$ is $1200\cdot\frac32\cdot\frac43\cdot\frac65=2880$, so by the valence formula a form of weight $4$ on $\Gamma_0(1200)$ that is not zero vanishes at infinity to the order at most $\frac4{12}\cdot2880=960$. A computation with exact rational numbers (Section \ref{sec:comp}) shows $a(D)=0$ for the $48$ values $D\le480$ with $D\equiv11,19\pmod{20}$. So $h=O(q^{481})$, $h^2=O(q^{962})$, and $h=0$. \qed

\begin{remark}\label{rem:orbit}
(a) Outside the two classes $F$ is not zero: $F=-\frac1{12}+\frac13q^3+\frac12q^4-q^6+q^7+\cdots$.

(b) The weight $3y-x$ is the sum of a geometric series. For $D\equiv3\pmod4$ and $(x_0,y_0)\in\cF(D)$ let $x_n+y_n\sqrt{15}=\eps^n(x_0+y_0\sqrt{15})$, $n\in\Z$. Then $\sum_{n\in\Z}(-1)^{y_n}\bigl(\sqrt{15}\,y_n-|x_n|\bigr)=(-1)^{y_0}(3y_0-x_0)$, because $(\eps-1)/(\eps+1)=\sqrt{15}/5$. In this form, with the sum over all solutions of $15y^2-x^2=D$, the relation comes out of the holomorphic projection of $G$ (\cite[Theorem 5.4]{Me}; \cite[Theorem 3.3]{IRR} for the projection at weight $2$); this is how it was first proved in the project.
\end{remark}

\section{The parity of $H(D-15y^2)$}\label{sec:parity}

We use the formula for the Hurwitz class number in terms of the class number $h(-d_0)$ of a fundamental discriminant $-d_0<0$ \cite[(2.1)]{CG} (there with $\sum_{d\mid f}\mu(d)\leg{-d_0}{d}\sigma_1(f/d)$ in place of the product, which is its Euler product): for $f\ge1$,
\begin{equation}\label{eq:Hformula}
H(d_0f^2)=\frac{2\,h(-d_0)}{w(-d_0)}\prod_{\ell^a\|f}\Bigl(1+\sum_{k=1}^{a}\ell^{k-1}\Bigl(\ell-\leg{-d_0}\ell\Bigr)\Bigr),
\end{equation}
where the product is over the prime powers exactly dividing $f$, $w(-3)=6$, $w(-4)=4$ and $w=2$ otherwise; and the fact from genus theory that the class group of $\Q(\sqrt{-d_0})$ has $2$-rank $t-1$ if $d_0$ has $t$ distinct prime divisors, so that $2^{t-1}\mid h(-d_0)$ \cite[Section 2 of the arXiv version]{VW}.

\begin{lemma}\label{lem:parity}
Let $D\equiv11$ or $59\pmod{60}$. For every odd $y$ with $15y^2<D$, $H(D-15y^2)$ is an even integer. Consequently
\[
\sum_{y\in\Z}(-1)^yH(D-15y^2)\equiv\sum_{k\in\Z}(-1)^kH(D-60k^2)\pmod4 .
\]
\end{lemma}

\begin{proof}
$N=D-15y^2\equiv3-3\equiv0\pmod4$. Write $N=d_0f^2$ with a fundamental discriminant $-d_0$. Now $d_0=3$ is impossible, since $3\nmid D$; $d_0=4$ is impossible, since $D=15y^2+4f^2$ gives $f^2\equiv D\equiv2\pmod3$; and $d_0=8$ is impossible, since $D=15y^2+8f^2$ gives $3f^2\equiv\pm1\pmod5$. If $d_0>8$ is even, it is divisible by $4$ and by an odd prime, so $h(-d_0)$ is even, and $H(N)$ is even by \eqref{eq:Hformula}. If $d_0>3$ is odd, then $f$ is even, and the factor of \eqref{eq:Hformula} at $\ell=2$ is even: its term $k=1$ is $2-\leg{-d_0}2$, which is odd, and the terms with $k\ge2$ are even.

For the congruence, $D-15y^2\ne0$, and the terms with $y$ and $-y$ are equal. The sum over odd $y$ is twice the sum over odd $y>0$, so it is divisible by $4$. The even $y=2k$ give $\sum_kH(D-60k^2)$, and this differs from the right side by $2\sum_{k\text{ odd}}H(D-60k^2)=4\sum_{k>0\text{ odd}}H(D-60k^2)$.
\end{proof}

\section{Proof of Theorem \ref{thm:master}}\label{sec:proofmaster}

Let $(\alpha,D)=(1,60n-1)$, $\psi=\psi_0$, or $(\alpha,D)=(3,60n+11)$, $\psi=\psi_1$, and let $\mathcal H_\alpha(q)=\sum_mH(60m+\frac{3\alpha^2-5}2)\,q^m$, the generating function of the class numbers $H(60m-1)$, respectively $H(60m+11)$; it has integer coefficients.

\emph{The coefficient of $\theta_4\psi$.} By Theorem \ref{thm:hecke} and Proposition \ref{prop:bij}, the coefficient of $q^n$ in $\theta_4\psi$ is $\sum_{(x,y)\in\cF(D)}\sigma_1$ with $\sigma_1=\sgn(X)\,(-1)^s=\eps_X(-1)^s$, in the notation of the proof of Proposition \ref{prop:bij}: $X=\eps_X(5y-x)$, $Y=\eps_Y(3y-x)=6s+1$.

\emph{The coefficient of $\theta_4\mathcal H_\alpha$.} It is $\sum_{k\in\Z}(-1)^kH(D-60k^2)$. By Lemma \ref{lem:parity} and Theorem \ref{thm:cnr} this is congruent modulo $4$ to $\sum_{(x,y)\in\cF(D)}(-1)^{y-1}(3y-x)$.

\emph{Comparison.} Fix $(x,y)\in\cF(D)$. The number $\tilde Y=3y-x$ is odd; let $\eta=\pm1$ with $\tilde Y\equiv\eta\pmod4$. Since $Y=6s+1\equiv2s+1\pmod4$, $(-1)^s\equiv Y=\eps_Y\tilde Y\pmod4$, so $(-1)^s=\eps_Y\eta$ and $\sigma_1=\eps_X\eps_Y\eta$. Let $\sigma_2=(-1)^{y-1}\eta\equiv(-1)^{y-1}(3y-x)\pmod4$. Then $\sigma_1\sigma_2=\eps_X\eps_Y(-1)^{y-1}=\eps_X\eps_Y(-1)^x$, and by the formula for $(-1)^{r+s}$ in the proof of Proposition \ref{prop:bij},
\[
\sigma_1\sigma_2=(-1)^{\frac{\alpha+1}2}\,(-1)^{r+s}=(-1)^{\frac{\alpha+1}2}\,\kappa(x).
\]
For two signs, $\sigma_1-\sigma_2\equiv1-\sigma_1\sigma_2\pmod4$. Summing over $\cF(D)$:
\[
c(\theta_4\psi;n)-c(\theta_4\mathcal H_\alpha;n)\equiv\sum_{(x,y)\in\cF(D)}\bigl(1-(-1)^{\frac{\alpha+1}2}\kappa(x)\bigr)=\begin{cases}2A(D),&\alpha=1,\\2B(D),&\alpha=3.\end{cases}\pmod4
\]
So $\theta_4\psi_0\equiv\theta_4\mathcal H_1+2\sum_nA(60n-1)q^n$ and $\theta_4\psi_1\equiv\theta_4\mathcal H_3+2\sum_nB(60n+11)q^n$ modulo $4$. Since $\theta_4=1+2\sum_{k\ge1}(-1)^kq^{k^2}$, we have $\theta_4^2\equiv1$ and $2\theta_4\equiv2\pmod4$; multiplying by $\theta_4$ gives the first form of Theorem \ref{thm:master}. The second form is equivalent to it (end of Section \ref{sec:indef}). \qed

\section{The classification}\label{sec:class}

In this section $D\equiv59$ or $11\pmod{60}$, $D=D_0f^2$ with $D_0$ squarefree, and $\cO=\Z[\sqrt{15}]$, $K=\Q(\sqrt{15})$, $\eps=4+\sqrt{15}$ as in the proof of Proposition \ref{prop:ideals}. By Theorem \ref{thm:master} we have to find $H(D)$ and $2A(D)$, $2B(D)$ modulo $4$.

\subsection{A character on $\Z[\sqrt{15}]$}
Let $\psi_5$ be the Dirichlet character modulo $5$ with $\psi_5(2)=i$. For $\alpha=x+y\sqrt{15}\in\cO$ whose norm $x^2-15y^2$ is prime to $30$ (so $x$ is prime to $15$ and $x+y$ is odd) let
\[
\chi_0(\alpha)=(-1)^y\,\leg x3\,\psi_5(x).
\]

\begin{lemma}\label{lem:chi0}
\begin{itemize}
\item[(a)] $\chi_0(\alpha\beta)=\chi_0(\alpha)\chi_0(\beta)$, $\chi_0(\alpha')=\chi_0(\alpha)$ for the conjugate $\alpha'$, and $\chi_0(-1)=\chi_0(\eps)=1$.
\item[(b)] For $(x,y)\in\cF(D)$: $\chi_0(x+y\sqrt{15})=\kappa(x)$ if $D\equiv59$, and $=i\,\kappa(x)$ if $D\equiv11\pmod{60}$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) The product of $x_1+y_1\sqrt{15}$ and $x_2+y_2\sqrt{15}$ is $x+y\sqrt{15}$ with $x\equiv x_1x_2\pmod{15}$ and $y=x_1y_2+x_2y_1$; since $x_j\equiv y_j+1\pmod2$, $y\equiv y_1+y_2\pmod2$. Conjugation changes the sign of $y$. $\chi_0(-1)=\leg{-1}3\psi_5(-1)=1$ and $\chi_0(\eps)=(-1)\leg43\psi_5(4)=1$.

(b) Here $y\equiv x+1\pmod2$, so $\chi_0=(-1)^{x+1}\leg x3\psi_5(x)$, which depends on $x$ modulo $30$ only and is even in $x$. Its values at $x=1,4,11,14$ are $1,1,-1,-1$, and at $x=2,7,8,13$ they are $i,i,-i,-i$; compare \eqref{eq:kappa}.
\end{proof}

By (a), $\chi_0$ is defined on quotients and is trivial on units, so $\chi((\alpha))=\chi_0(\alpha)$ is a character of the group of principal fractional ideals prime to $30$. The prime ideal $\fp_7=(7,1+\sqrt{15})$ is not principal, since $x^2-15y^2=\pm7$ is impossible modulo $5$, and $\fp_7^2=(8+\sqrt{15})$: the element $8+\sqrt{15}=7+(1+\sqrt{15})$ of $\fp_7$ has the norm $49$ and is not divisible by $7$. As the class number is $2$, every fractional ideal prime to $30$ is $(\alpha)$ or $\fp_7(\alpha)$, and $\chi$ extends to a character of the group of all of them, by the choice of a value $\chi(\fp_7)$ with $\chi(\fp_7)^2=\chi_0(8+\sqrt{15})=-i$. We fix one of the two extensions. An ideal whose norm $m$ is prime to $5$ is principal if and only if $m\equiv\pm1\pmod5$: if it is $(x+y\sqrt{15})$, then $\pm m\equiv x^2$; and the converse was shown in the proof of Proposition \ref{prop:ideals}.

\begin{lemma}\label{lem:primes}
Let $p\ge7$ be a prime.
\begin{itemize}
\item[(i)] If $\chi_{60}(p)=-1$, then $(p)$ is a prime ideal (`$p$ is inert').
\item[(ii)] If $p\equiv1,11,49,59\pmod{60}$, then $(p)=\fp\fp'$ with principal prime ideals, and $\chi(\fp')=\chi(\fp)$.
\item[(iii)] If $p\equiv\pm7,\pm17\pmod{60}$, then $(p)=\fp\fp'$ with prime ideals that are not principal, and $\chi(\fp')=-\chi(\fp)$.
\end{itemize}
\end{lemma}

\begin{proof}
The primes with $\chi_{60}(p)=1$ are those in the eight classes of (ii) and (iii), and they split. In (ii) $p\equiv\pm1$ and in (iii) $p\equiv\pm2\pmod5$. In (ii), $\fp=(\pi)$ and $\chi(\fp')=\chi_0(\pi')=\chi_0(\pi)$. For $\fp_7$: $\chi(\fp_7)\chi(\fp_7')=\chi_0(7)=\psi_5(2)=i$ and $\chi(\fp_7)^2=-i$, so $\chi(\fp_7')=-\chi(\fp_7)$. Every other non-principal $\fp$ is $\fp_7(\beta)$ with $\beta\in K$, and then $\fp'=\fp_7'(\beta')$ with $\chi_0(\beta')=\chi_0(\beta)$.
\end{proof}

For a positive integer $m$ prime to $30$ let $\nu(m)$ be the number of ideals of norm $m$ and $S(m)=\sum\chi(\fa)$ the sum over these ideals. Both are multiplicative, and by Lemma \ref{lem:primes}, for a prime power $p^e$:
\begin{equation}\label{eq:local}
\begin{array}{lll}
p\text{ inert:}&\nu(p^e)=[e\text{ even}],&S(p^e)=[e\text{ even}]\,\chi_0(p)^{e/2};\\
p\text{ as in (ii):}&\nu(p^e)=e+1,&S(p^e)=(e+1)\,\chi(\fp)^e;\\
p\text{ as in (iii):}&\nu(p^e)=e+1,&S(p^e)=[e\text{ even}]\,\chi(\fp^2)^{e/2}.
\end{array}
\end{equation}
In each line $S(p^e)$ is $0$ or a fourth root of unity times $1$ or $e+1$. On the other hand, by Proposition \ref{prop:ideals} and its proof the ideals of norm $D$ are the ideals $(x\pm y\sqrt{15})$ with $(x,y)\in\cF(D)$, so by Lemma \ref{lem:chi0}
\begin{equation}\label{eq:SD}
\nu(D)=2R(D),\qquad S(D)=2u\,\bigl(A(D)-B(D)\bigr),\qquad u=1\ (D\equiv59),\quad u=i\ (D\equiv11).
\end{equation}

\subsection{The two terms modulo $4$}
The classes $1,11,49,59$ are a subgroup $U$ of $(\Z/60)^\times$, and $\pm7,\pm17$ are a coset of $U$. A square prime to $60$ is $\equiv1$ or $49$, so $D_0$ is in $U$. We say that $D$ is \emph{of odd type} if $D=p^{4a+1}m^2$ with a prime $p\nmid m$; by Corollary \ref{cor:parity} this is the case in which $R(D)$, and the coefficient, is odd.

\begin{lemma}\label{lem:T}
Let $D$ be not of odd type. Then $2A(D)\equiv2B(D)\pmod4$, and this number is $\equiv2\pmod4$ if and only if $D_0=pq$ with primes $p,q\equiv\pm7,\pm17\pmod{60}$ and $v_p(D)\equiv v_q(D)\equiv1\pmod4$.
\end{lemma}

\begin{proof}
$R(D)$ is even, so $A(D)\equiv B(D)\pmod2$. Call the primes with odd exponent in $D$, that is the prime factors of $D_0$, the odd primes of $D$.

\emph{Case 1: an odd prime of $D$ is inert.} Then $\nu(D)=0$, $\cF(D)$ is empty, and $A=B=0$.

\emph{Case 2: no odd prime is inert, and one is as in Lemma \ref{lem:primes} (iii).} Then $S(D)=0$ by \eqref{eq:local}, so $A=B$ by \eqref{eq:SD}, and $2A=R(D)=\frac12\nu(D)$. In $\nu(D)$ the factors of the primes with even exponent are odd, so $v_2(2A)=\sum_{\ell\mid D_0}v_2(v_\ell(D)+1)-1$. Since $D_0\in U$ is a product of split primes, the number of its prime factors in the coset $\pm7,\pm17$ is even; it is at least $2$. So $2A\equiv2\pmod4$ if and only if $D_0$ has exactly two prime factors and both have $v_\ell(D)\equiv1\pmod4$; and then both are $\equiv\pm7,\pm17$.

\emph{Case 3: all odd primes are as in Lemma \ref{lem:primes} (ii).} By \eqref{eq:local}, $S(D)=\zeta\,\nu(D)/k$, where $\zeta$ is a fourth root of unity and $k$ is the product of the numbers $e+1$ over the primes as in (iii), which have even $e$; so $k$ is odd. With \eqref{eq:SD}, $A-B=\pm R(D)/k$. So $A-B$ and $R$ have the same $2$-adic valuation, which is at least $1$, and $2A=R+(A-B)\equiv0\pmod4$.
\end{proof}

\begin{lemma}\label{lem:H4}
Let $D$ be not of odd type. Then $H(D)\equiv2\pmod4$ if $D_0=pq$ with two primes, $v_p(D)\equiv v_q(D)\equiv1\pmod4$ and $\leg pq=-1$; in all other cases $H(D)\equiv0\pmod4$.
\end{lemma}

\begin{proof}
$D_0\equiv D\equiv3\pmod4$ and $D_0>3$, so $-D_0$ is a fundamental discriminant and \eqref{eq:Hformula} reads $H(D)=h(-D_0)\prod_{\ell^a\|f}F_\ell$ with $F_\ell=1+\sum_{k=1}^a\ell^{k-1}(\ell-\leg{-D_0}\ell)$; all $\ell$ are odd. If $\ell\nmid D_0$, then $F_\ell$ is odd. If $\ell\mid D_0$, then $v_\ell(D)=2a+1$ and $F_\ell=1+\ell+\cdots+\ell^a$: this is odd if $a$ is even; if $a$ is odd it is divisible by $1+\ell$, so it is even, and divisible by $4$ if $\ell\equiv3\pmod4$. Let $t$ be the number of prime factors of $D_0$; then $2^{t-1}\mid h(-D_0)$ \cite[Theorem 2.1]{CG}.

If $t\ge3$, then $4\mid H(D)$. If $t=1$, $D_0=p\equiv3\pmod4$ and $v_p(D)\equiv3\pmod4$ because $D$ is not of odd type; so $4\mid F_p$. Let $t=2$, $D_0=pq$; then $h(-pq)$ is even. If $v_p(D)$ or $v_q(D)$ is $\equiv3\pmod4$, one of the $F_\ell$ is even and $4\mid H(D)$. Otherwise all $F_\ell$ are odd and $H(D)\equiv h(-pq)\pmod4$. One of $p,q$ is $\equiv1$ and the other $\equiv3\pmod4$, and for such primes $h(-pq)\equiv0$ or $2\pmod4$ according as $\leg pq=+1$ or $-1$ \cite[Proposition 4, (13), (14)]{Pi} (see also \cite[Theorem 2.3]{CG}).
\end{proof}

\subsection{Proof of Theorem \ref{thm:class} and of Corollary \ref{cor:prog}}
\emph{Theorem \ref{thm:class}.} By Lemma \ref{lem:f} it is enough to treat $\psi_0$ and $\psi_1$. Part (1) is Corollary \ref{cor:parity}. Let $D$ be not of odd type. By Theorem \ref{thm:master}, $c(n)\equiv H(D)+2A(D)$ or $H(D)+2B(D)\pmod4$, and by Lemmas \ref{lem:T} and \ref{lem:H4} each of the two terms is $0$ or $2$ modulo $4$; they are $0$ unless $D_0=pq$ and $v_p(D)\equiv v_q(D)\equiv1\pmod4$. In that case $D_0\in U$ and $\chi_{60}(D_0)=1$ show that either both $p,q$ are $\equiv\pm7,\pm17\pmod{60}$ or neither is. In the first case the term $2A$ is $2$, and the sum is $2$ if and only if $H(D)\equiv0$, that is $\leg pq=+1$. In the second case the term $2A$ is $0$, and the sum is $2$ if and only if $\leg pq=-1$. \qed

\emph{Corollary \ref{cor:prog}.} The last sentence is contained in Theorem \ref{thm:class}. Let $p\,\|\,D$. In (a) and (b) $D/p$ is not a square: in (a) it is not a square modulo $p$, and in (b) $D=pm^2$ would give $p\equiv11$ or $59$. So in (a), (b), (c) $D_0$ has at least two prime factors and $c(n)$ is even. If $D_0=pq$, then $D/p=q^em^2$ with $e$ odd and $p\nmid m$, so $\leg{D/p}p=\leg qp=\leg pq$. In (a) the pair is of the first kind and $\leg pq=-1$; in (b) and (c) it is of the second kind and $\leg pq=+1$. By Theorem \ref{thm:class}, $c(n)\equiv0\pmod4$. \qed

\begin{remark}\label{rem:counts}
(a) Among the $60001$ coefficients $c(\psi_0;n)$, $1\le n\le30000$, and $c(\psi_1;n)$, $0\le n\le30000$, there are $18404$ odd ones, $14337$ that are $\equiv2$ and $27260$ that are $\equiv0\pmod4$; Theorem \ref{thm:class} gives the class of each of them correctly (Section \ref{sec:comp}).

(b) The class $2$ has two sources, which can cancel. One is the $4$-rank of the class group of $\Q(\sqrt{-pq})$, through $H(D)$. The other is the class group of $\Q(\sqrt{15})$, through $2A(D)$: for a pair of primes whose prime ideals are not principal, the character sum $S(D)$ vanishes and the number of representations $R(D)$ alone decides.
\end{remark}

\section{Formalisation, computations, literature search, concordance}\label{sec:comp}

\subsection*{Formalisation}
The results of this paper are formalised in Lean~4 (version 4.36.0, with Mathlib) in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{lean/}, in the form in which they were first stated in the notes of the repository (see the concordance below); the formal proofs depend on the three standard axioms of Lean only, and on no statement from the literature. The declarations, in the namespace \texttt{MockTheta}, are:
\begin{itemize}
\item Section \ref{sec:results}: \texttt{N72.n72\_theorem263} (Theorem \ref{thm:master}, both forms); \texttt{N72.n72\_theorem246} and \texttt{N72.n72\_corollary106} (Theorem \ref{thm:class}); \texttt{N72.n72\_corollary100} (Corollary \ref{cor:prog}); \texttt{N25.n25\_lemmaP311\_a} (Lemma \ref{lem:f}, with two further statements that are not used here).
\item Section \ref{sec:hecke}: \texttt{T4.lemmaP329\_full} (Lemma \ref{lem:pairs} and Theorem \ref{thm:hecke}; as formal series over every field, and with absolute convergence of the double sums for complex $|q|<1$); Bailey's lemma and the inversion are proved there.
\item Section \ref{sec:indef}: \texttt{N25.n25\_lemmaP312} (Propositions \ref{prop:bij} and \ref{prop:ideals} as statements about the coefficients of $\cM_0$, $\cM_1$ and about $R(D)$, and Corollary \ref{cor:parity}).
\item Section \ref{sec:cnr}: \texttt{N72.n72\_P330} (Theorem \ref{thm:cnr}).
\item Section \ref{sec:parity}: \texttt{N25.n25\_lemmaP331} (Lemma \ref{lem:parity}).
\item Section \ref{sec:class}: \texttt{N25.n25\_lemmaP313} (Lemmas \ref{lem:chi0}, \ref{lem:primes}, \ref{lem:T} and \eqref{eq:SD}).
\end{itemize}
Differences. Section \ref{sec:cnr} follows the formal proof of Theorem \ref{thm:cnr} (files \texttt{N72Vig15.lean}, \texttt{N72Law.lean}, \texttt{N72P330.lean}, \texttt{N72Check330.lean}), with these differences: there the indefinite theta series is $120\,\widehat N$, with the linear factor $120y-30x$; its transformation law is proved directly, through Gauss sums, and not taken from the theorem of Vign\'eras; Zagier's theorem is proved there as well, from a class number relation of Kronecker and Hurwitz that is proved in an elementary way; the projection to the classes of $D$ is made in one step, with the translations by $j/20$; and the finite computation covers $D<600$ and is carried out in the kernel of Lean. Lemma \ref{lem:parity} is proved there by a count of reduced forms and not from \eqref{eq:Hformula}. Lemma \ref{lem:H4} is not a declaration of its own: the class number modulo $4$ is determined inside the proof of Theorem \ref{thm:class}, by reduction theory and genus characters, without the results of Pizer and of Chen and Garvan. Lemma \ref{lem:primes} is formalised for integral ideals. Not formal declarations of their own: the lemmas and propositions of Section \ref{sec:cnr} in the form of this paper, Remark \ref{rem:orbit}, Remark \ref{rem:counts}, and the comparisons with the literature. Each formal statement listed was compared with the statement of the note by a second model (file \texttt{docs/lean-review.md} of the repository; verdict `matches' in every case). The paper differs from the notes in the notation, in the proof of Theorem \ref{thm:cnr}, and in the places named in the concordance.

\subsection*{Computations}
The ancillary files contain three programs with their logs; together $54$ checks, all of which pass, in half a minute.
\begin{itemize}
\item \texttt{anc/m4\_hecke.py} (Python~3, exact integer power series up to $q^{259}$; 20 checks): \eqref{eq:mod2}; the steps of the proof of Lemma \ref{lem:pairs} as identities of polynomials, the two Bailey pairs and the inversion for $n\le7$; the four identities of Theorem \ref{thm:hecke}; that the forms of Andrews, Wang and Bringmann--Lovejoy--Rolen are the same sums; that (6.3) of \cite{An86} fails as printed, at $q^2$, and holds with the corrected exponent; Proposition \ref{prop:bij} ($554$ points) and Proposition \ref{prop:ideals}; Corollary \ref{cor:parity}; Watson's two relations and Lemma \ref{lem:f}.
\item \texttt{anc/m4\_classnumber.py} (Python~3 with mpmath and sympy; 17 checks). Exactly, with class numbers counted by reduced forms up to $16000$: Lemma \ref{lem:Nhat} for $D<1500$; Theorem \ref{thm:cnr} for the $300$ values $D<3000$; the $48$ values $D\le480$ of the proof and the index $2880$; Lemma \ref{lem:parity} ($5792$ values) and \eqref{eq:Hformula} ($1933$ pairs); Theorem \ref{thm:master} in both forms for $n<260$ and the steps of its proof; Remark \ref{rem:orbit} (b). Symbolically: the equation \eqref{eq:Vig} for the kernel $P$, and that it fails without the Gaussian term. Numerically: the transformation laws of $\widehat N$ (Proposition \ref{prop:Nmod}) and of $\theta_4(15\tau)\widehat{\mathcal H}$ (Lemma \ref{lem:G}) for three matrices of $\Gamma_0(240)$, with relative errors below $10^{-21}$ and $10^{-14}$.
\item \texttt{anc/m4\_classification.py} (Python~3, exact integers; 17 checks): Theorem \ref{thm:class} directly against the coefficients modulo $4$ for all $n\le30000$ ($60001$ values; the counts are in Remark \ref{rem:counts}); Lemma \ref{lem:f} modulo $4$ on the same range; Corollary \ref{cor:prog} ($9928$, $17901$ and $5199$ cases of (a), (b), (c), and $13313$ of the last sentence); the six progressions for $p=7$ and the $\frac{p-1}2$ classes for $p=13,17,19,23,43,101$; Lemma \ref{lem:chi0}; \eqref{eq:SD}; the three cases in the proof of Lemma \ref{lem:T} separately, and the lemma, for $n<8000$; Pizer's congruence for $10339$ pairs of primes and Lemma \ref{lem:H4} for $D<240000$, with class numbers counted by reduced forms; Theorem \ref{thm:master} again for $n<3999$.
\end{itemize}

\subsection*{The literature search}
The search was made by a separate session of Claude Opus 5.5 with access to the papers; its reports are in the folder \texttt{psi\_star/literature/} of the repository, in the files \texttt{s19-}, \texttt{l32-}, \texttt{l33-}, \texttt{l34-} and \texttt{l35-readings-*.md}. For results modulo $4$ or $8$ on mock theta functions of the fifth or tenth order it went through the works that cite \cite{CG} (21) and \cite{Wa} (15) in the lists it could reach, and made searches by keywords; nothing was found. The statements quoted from \cite{ABMP}, \cite{AB2}, \cite{An84}, \cite{An86}, \cite{BLR}, \cite{CC}, \cite{CG}, \cite{HZ}, \cite{IRR}, \cite{Me}, \cite{Pi}, \cite{Ri}, \cite{Sch}, \cite{VW}, \cite{Vi2}, \cite{Wa}, \cite{Wat}, \cite{WR} were read by that session from the page images; the misprint in \cite[(6.3)]{An86} was compared with the page and tested numerically. Not obtained, and therefore cited from a summary or not at all: the paper \cite{Vi} (we use the summary \cite{Vi2}); the paper of Humbert of 1907 with class number relations of this shape for other forms, of which one, for $8y^2$, is quoted as (1.2) in \cite{CC}; and the papers of R\'edei and Reichardt and of Hasse on the class number of $\Q(\sqrt{-pq})$ modulo $4$. It is possible that a relation like Theorem \ref{thm:cnr} is in Humbert's paper.

\subsection*{Concordance}
The repository numbers its notes as addenda. The statements are from the addenda v235 and v244. Theorem \ref{thm:master} is Theorem 263 of v244 (Observation M98 of v235, found numerically). Theorem \ref{thm:class} is Theorem 246 of v235 and Corollary 106 of v244; Corollary \ref{cor:prog} is Corollary 100 of v235, whose part (d) is the last sentence here. Lemma \ref{lem:f} is the first statement of Lemma P311 (a) of v235. Lemma \ref{lem:pairs} and Theorem \ref{thm:hecke} are Lemma P329 (a), (b) of v244. Propositions \ref{prop:bij}, \ref{prop:ideals} and Corollary \ref{cor:parity} are Lemma P312 (a), (b), (c) of v235. Theorem \ref{thm:cnr} is Lemma P330 of v244; the proof there is by holomorphic projection, and the proof here is another one (see above). Lemma \ref{lem:parity} is Lemma P331 of v244, and Section \ref{sec:proofmaster} is the proof of Theorem 263. Lemmas \ref{lem:chi0}, \ref{lem:primes}, \ref{lem:T} are Lemma P313 (a) to (d) of v235, where case 3 of the proof of Lemma \ref{lem:T} is argued with the signs; Lemma \ref{lem:H4} is in the proof of Theorem 246, with a reference that is replaced here by \cite{Pi}. Notation: the addenda write $A_0$, $B_0$, $R_0$ and $A_1$, $B_1$, $R_1$ for $A$, $B$, $R$ in the two cases, $-F_3(1,1;q)$ and $F_1(1,1;q)$ for $\cM_0$, $\cM_1$, and $\theta_4(0,q)$ for $\theta_4(q)$. Not taken over: the second half of Lemma P311 (a) and Lemma P311 (b) of v235 (the coefficients of $\psi_0$, $\psi_1$ on the other half of the indices as coefficients of products, modulo $4$), which are not needed for the results.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems: Gemini Neon (Google) found the statements and wrote the first proofs; Claude Opus 5.5 (Anthropic) checked them with separate programs and carried out the literature search; Claude Fable 5.2 (Anthropic) wrote the paper and the programs of Section \ref{sec:comp}, derived the statements again, and wrote the proof of the class number relation in the form given here, after the formalisation, which was written by further sessions of the two Anthropic systems. The author directed the project and is responsible for the content.

\end{document}